\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.3in,textheight=8.82in,headheight=15pt,headsep=15pt,footskip=27pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,lmodern,microtype,xcolor,fancyhdr}
\usepackage[unicode,colorlinks]{hyperref}
\definecolor{accent}{HTML}{164E61}
\hypersetup{linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdfauthor={Mingon Kim},pdftitle={Exceptional multiplicities for almost covers of the Boolean cube}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\newcommand{\Z}{\mathbb Z}

\newcommand{\one}{\mathbf 1}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\DeclareMathOperator{\lcm}{lcm}

\newcommand{\Sg}{\mathcal S_n}
\newcommand{\I}{\mathcal I}
\newcommand{\e}{\mathrm e}
\title{Exceptional multiplicities for almost covers of the Boolean cube}
\author{Mingon Kim}
\date{December 28, 2026}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Exceptional multiplicities for almost covers\\[3pt] of the Boolean cube\par}
\vspace{.3em}
{\large Mingon Kim}\\[2pt]
{\small Independent researcher, Busan, Republic of Korea\quad
\href{https://orcid.org/0009-0004-3573-9929}{ORCID 0009-0004-3573-9929}}\\[2pt]
{\small Preprint\quad December 28, 2026}
\end{center}
\begin{abstract}
An almost $k$-cover of the Boolean $n$-cube covers each nonzero vertex at least $k$ times by affine hyperplanes avoiding the origin. We determine how often the minimum size exceeds $\lceil kH_n\rceil$, where $H_n$ is the $n$th harmonic number. The natural density in $k$ is $\exp(-nh(1/3)+o(n))$ as $n\to\infty$, with $h$ the binary entropy in natural units. A central interval of binomial denominators suffices for the upper bound. A prime just above $n/3$ gives the reverse bound. We also prove that Zhang's eventual formula holds for $k\ge(10n^4+2n)3^n$ by restricting the generating hyperplanes and reducing their coefficients two degrees at a time. Exceptions recur precisely for $n=5$ and $n\ge9$. The optimal uniform additive constant above $kH_n$ for sufficiently large $k$ in each dimension is $61/60$.
\end{abstract}
\section{Introduction}

For $n,k\ge1$, write $f(n,k)$ for the minimum cardinality of a multiset of real affine hyperplanes avoiding the origin and covering each other point of $\{0,1\}^n$ at least $k$ times. A hyperplane is counted with its multiplicity. Write
\[
 H_n=\sum_{s=1}^n\frac1s=\frac{a_n}{d_n}\quad\text{in lowest terms},\qquad
 \delta_k=\ceil{kH_n}-kH_n .
\]
Clifton and Huang \cite{CH} identified the fractional optimum $kH_n$. Call $k$ \emph{exceptional} in dimension $n$ if $f(n,k)>\ceil{kH_n}$. Das, Djaljapayan, Lin and Yu \cite[Theorem 10 and Remark 11]{DDLY} showed that in every sufficiently large dimension at least $(\e/2)^{n+o(n)}$ residue classes modulo $d_n$ are exceptional. Zhang \cite[Theorem 6]{Z} subsequently characterized all exceptional multiplicities for fixed $n$ and sufficiently large $k$.

How large a fraction of the residue classes do these exceptions occupy? Write $\rho_n$ for their natural density in the positive integers $k$. Write $E_n$ for the largest value of $\delta_k$ attained by infinitely many exceptional $k$, with $E_n=0$ if there are none. All logarithms are natural. Put $h(x)=-x\log x-(1-x)\log(1-x)$.

\begin{theorem}\label{th:rate}
The density exists for every $n$. As $n\to\infty$,
\[
 \log\rho_n=-\lambda n+o(n),\qquad
 \lambda=h(1/3)=\log 3-\tfrac23\log 2 .
\]
We have $\rho_n\le E_n\le2\rho_n$, so the same asymptotic holds for $\log E_n$. Assuming the Riemann hypothesis, both remainders are $O(\sqrt n\log n)$.
\end{theorem}

Since $\log d_n=n+o(n)$ by Boyd \cite[\S5]{Boyd}, the lower bound of \cite[Remark 11]{DDLY} gives a density of at least $\exp(-n\log 2+o(n))$. Theorem~\ref{th:rate} gives the exact exponential rate, with $\lambda=0.636514\ldots<\log 2$. Equivalently, there are $\exp((1-\lambda)n+o(n))$ exceptional classes per period. The limit in $k$ is taken first. We make no assertion about the regime of fixed $k$ and growing $n$.

\subsection{The semigroup and an effective range}
Put $m=\ceil{n/2}$ and define
\[
 q_s=s\binom ns=n\binom{n-1}{s-1},\quad Q_n=q_m,\quad
 L_n=\lcm(1,\ldots,n),\qquad
 \Sg=\sum_{s=1}^m\frac{1}{q_s}\Z_{\ge0}.
\]
Here $q_s=q_{n+1-s}$ and $q_s$ increases up to $s=m$. We use Zhang's formula \cite[Theorem 6]{Z}
\begin{equation}\label{eq:formula}
 f(n,k)=\ceil{kH_n}+\one_{\{\delta_k\notin\Sg\}} .
\end{equation}
Zhang proved \eqref{eq:formula} for all sufficiently large $k$ in each dimension, resolving the bounded-error question of Clifton and Huang \cite[Question 3.5]{CH} and the eventual rounding questions of \cite[Questions 14--15]{DDLY}. The next theorem makes the range smaller in dimensions $n\ge4$.

\begin{theorem}\label{th:onset}
For all $n\ge1$, \eqref{eq:formula} holds whenever
\[
                      k\ge K_n=(10n^4+2n)3^n .
\]
An optimal multiset in this range can be chosen from the restricted family in Section~\ref{sec:onset}.
\end{theorem}

The sufficient threshold in \cite[(17)]{Z} is $3^n(2Q_n+n^2 2^n(L_n-1))$. To compare them, note that $L_n\ge Q_n\ge 2^{n-1}$ by Lemma~\ref{lem:middle} below and the average entry of the $(n-1)$st binomial row. For $n\ge5$ we have $2^n(2^{n-1}-1)>10n^2$, first at $n=5$ and then by induction since the left side grows by a factor greater than four. Also $Q_n\ge n$. At $n=4$ the bounds are $208008$ here and $230040$ in \cite{Z}. The earlier bound is smaller for $n=1,2,3$. Neither comparison identifies the first valid multiplicity.

\begin{theorem}\label{th:constant}
There are infinitely many exceptional $k$ precisely when $n=5$ or $n\ge9$. For every $n$ and every $k\ge K_n$,
\[
                0\le f(n,k)-kH_n\le61/60 .
\]
Equality on the right holds exactly for $n=5$ and $k\equiv7\pmod{60}$.
\end{theorem}

The five-dimensional obstruction already appears in \cite[before Question 3.5]{CH} and \cite[\S4.4]{Z}. Zhang's Lemma~8 implies the upper bound for $n\ge60$ directly. We obtain it in all dimensions from the same estimate that controls the frequency.

\subsection{The arithmetic of one period}
Since $(a_n,d_n)=1$, the numerator of $\delta_k$ over $d_n$ is the least nonnegative residue of $-ka_n$ modulo $d_n$. Each numerator occurs once in a period. Define
\[
 G_n=\{0\le j<d_n:j\in\Z,\ j/d_n\notin\Sg\},\qquad
 J_n=\max(G_n\cup\{0\}).
\]
Thus \eqref{eq:formula} gives $\rho_n=|G_n|/d_n$ and $E_n=J_n/d_n$. The finitely many $k$ preceding the valid range do not affect either quantity. As $0\notin G_n$, we have $|G_n|\le J_n$. If $J_n>0$, at least one of $j,J_n-j$ belongs to $G_n$ for every $0\le j\le J_n$, by additivity. Counting gives $J_n+1\le2|G_n|$. This proves the comparison in Theorem~\ref{th:rate}. Additivity also gives the criterion of \cite[\S4.4]{Z}
\begin{equation}\label{eq:one}
                  G_n=\varnothing\quad\Longleftrightarrow\quad 1/d_n\in\Sg .
\end{equation}
When $d_n=1$, use $1=n/q_1$. We next estimate the largest possible gap on the finer grid $L_n^{-1}\Z$.
\section{A short interval of denominators}\label{sec:layers}

Farhi's identity for a full row of Pascal's triangle \cite{Farhi} gives $\lcm_{1\le s\le n} q_s=L_n$. The upper bound on $\rho_n$ needs a shorter interval in which \emph{all} generators $1/q_s$ are small. We can choose a different index for each prime. Write $u=\floor{n/3}$.

\begin{lemma}\label{lem:middle}
For every $n\ge1$ we have
\[
                  \lcm_{u<s\le m} q_s=L_n .
\]
\end{lemma}
\begin{proof}
For a prime $p$, Legendre's formula applied to $q_s=n!/((s-1)!(n-s)!)$ gives
\begin{equation}\label{eq:carry}
 v_p(q_s)=\sum_{\substack{c=p^j\le n\\j\ge1}}
             \one_{\{(s-1)\bmod c\,\ge\, n\bmod c\}} .
\end{equation}
Indeed each summand is $\floor{n/c}-\floor{(s-1)/c}-\floor{(n-s)/c}$. Compare the binomial version in \cite[Lemma 4.1]{Huber}. In particular $q_s\mid L_n$.

Every integer $1\le c\le n-u$ has a multiple in $(u,n-u]$. Use $c$ itself if $c>u$. Otherwise the first multiple above $u$ is at most $2u\le n-u$. Fix $p\le n$ and let $b=p^j$ be its largest power at most $n$. If $b\le n-u$, choose such a multiple $s$ of $b$. For every power $c$ of $p$ up to $b$ the residue of $s-1$ is $c-1$, so all $j$ terms in \eqref{eq:carry} contribute.

If $b>n-u$, choose a multiple $s$ of $b/p\le n/2$ in the same interval. This accounts for all the lower powers. At $c=b$ we have $s<b$, $n<2b$, and $s-1\ge u>n-b$. Thus the term for $b$ contributes as well. In either case $b\mid q_s$. Replacing $s$ by $n+1-s$ if $s>m$ preserves $q_s$ and leaves the index above $u$. This proves the reverse divisibility.
\end{proof}

\subsection{A bound for the missing sums}
After multiplication by $L_n$ the problem is a numerical semigroup problem with generators $L_n/q_s$. Hwang and Song \cite{HS} study semigroups generated by binomial coefficients themselves. Here the order of the reciprocal generators matters for the estimate. Brauer's bound \cite{Brauer} for an ordered list $c_1,\ldots,c_\ell$ of positive integers with $g_i=\gcd(c_1,\ldots,c_i)$ and $g_\ell=1$ bounds every missing integer by
\[
                -c_1+\sum_{i=2}^\ell(g_{i-1}/g_i-1)c_i .
\]
In the order $L_n/q_m,\ldots,L_n/q_{u+1}$ the ratio at the insertion of $L_n/q_s$ divides $s$, since $s/q_s=(n-s)/q_{s+1}$. We give the resulting weaker bound directly, keeping track of the endpoint.

\begin{prop}\label{pr:gap}
If $x\in L_n^{-1}\Z$ and $x\notin\Sg$, then
\[
            x\le B_n:=\sum_{s=u+1}^{m-1}\frac{s-1}{q_s}-\frac1{Q_n}.
\]
For $n\ge9$,
\begin{equation}\label{eq:cost}
 B_n<\frac{m-u-1}{\binom n{u+1}}
      \le\frac{n^2}{q_{u+1}} .
\end{equation}
For all $n$ we have $B_n<1/n$ and $B_n\le1/60$, with equality in the second bound only at $n=5$.
\end{prop}
\begin{proof}
Put $D_s=\lcm(q_s,\ldots,q_m)$. By Lemma~\ref{lem:middle}, $D_{u+1}=L_n$. For $s<m$, B\'ezout's identity gives
\[
 D_s^{-1}\Z=q_s^{-1}\Z+D_{s+1}^{-1}\Z .
\]
An integral coefficient of $1/q_s$ can be reduced to $0,\ldots,s-1$ by transferring multiples of $s/q_s$ to the second summand. Consequently
\[
 x=\sum_{s=u+1}^{m-1}\frac{b_s}{q_s}+\frac{z}{Q_n},
 \qquad 0\le b_s<s,\quad b_s,z\in\Z .
\]
If $x$ is missing then $z\le-1$, as required. The converse can fail. For instance $L_{15}B_{15}=101$ while $L_{15}\mathcal S_{15}$ has largest gap $25$. Its generators below $26$ are $7,8,12,24$, which miss $25$ and generate $26,\ldots,32$.

For $n\ge9$, each summand before the subtraction is at most $1/\binom n{u+1}$ by monotonicity up to $\floor{n/2}$. This gives \eqref{eq:cost}. Furthermore $m-u-1\le n/5$ and
\[
       \binom n{u+1}\ge\binom n4\ge\max(14n,n^2).
\]
For the last estimates, $4\binom n4=n\binom{n-1}3$ and $\binom{n-1}3\ge56$. Also $3\binom{n-1}3=(n-1)\binom{n-2}2\ge21(n-1)$. The two desired inequalities follow. Direct substitution for $n=1,\ldots,8$ gives, in order,
\[
           -1,\quad-\tfrac12,\quad-\tfrac16,\quad-\tfrac1{12},
           \quad\tfrac1{60},\quad-\tfrac1{60},\quad\tfrac1{84},\quad\tfrac1{120} .
           \qedhere
\]
\end{proof}
\section{Frequency of exceptional multiplicities}\label{sec:frequency}

The first index in Lemma~\ref{lem:middle} is close to necessary. A prime $p$ just to the right of $n/3$ is absent from every denominator indexed by $p<s\le m$. This gives an obstruction for an entire interval of small numerators.

\begin{lemma}\label{lem:prime}
Let $p>3$ be prime with $2p\le n<3p$. Then $p\mid d_n$. If $j$ is a positive integer with $j q_p<d_n$ and $p\nmid j$, then $j\in G_n$. In particular, when $d_n\ge2q_p$,
\begin{equation}\label{eq:lower}
                          \rho_n\ge\frac1{4q_p}.
\end{equation}
\end{lemma}
\begin{proof}
The terms $1/p$ and $1/(2p)$ are the only terms of $H_n$ whose denominators are multiples of $p$. In the localization of $\Z$ at $p$ we have $pH_n\equiv3/2\not\equiv0\pmod p$, proving $p\mid d_n$.

Suppose $p<s\le m$. Then $s<2p$, $p\le n-s<2p$, and $p\le s-1<2p$. Here $n-s\ge p$ follows from $2p\le n$ and $s\le\ceil{n/2}$. As $p^2>n$, the valuations of $n!$, $(s-1)!$ and $(n-s)!$ are $2,1,1$, respectively. Hence $p\nmid q_s$. A nonnegative sum smaller than $1/q_p$ can only use these indices, as each earlier generator costs at least $1/q_p$. Its reduced denominator is prime to $p$, which excludes $j/d_n$.

Put $r=\floor{d_n/(2q_p)}$. Each of the pairs $(2i,2i+1)$ for $0\le i<r$ contains a positive integer prime to $p$, strictly below $d_n/q_p$. Thus $|G_n|\ge r\ge d_n/(4q_p)$ when $d_n\ge2q_p$.
\end{proof}

\begin{prop}\label{pr:sandwich}
Under the hypotheses of Lemma~\ref{lem:prime} with $d_n\ge2q_p$, set $b=\floor{(n+1)/3}$. Then
\begin{equation}\label{eq:sandwich}
 \frac{2^{n-p}}{4n\,3^n}\le\rho_n\le E_n\le
                    \frac{2n^3\,2^{n-b}}{3^n}.
\end{equation}
\end{prop}
\begin{proof}
We have $n\ge10$ and $d_n\mid L_n$. For $J_n>0$, Proposition~\ref{pr:gap} applied to $J_n/d_n$ yields $E_n\le n^2/q_{u+1}$. The same inequality holds when $J_n=0$.

Consider $W_i=2^{n-i}\binom ni$ for $0\le i\le n$. These numbers sum to $3^n$ and attain a maximum at $b$, since $2(i+1)W_{i+1}=(n-i)W_i$. As $b\le u+1\le n/2$,
\[
 \begin{aligned}
  2^{n-p}q_p &= pW_p\le n3^n,\\
  3^n &\le(n+1)W_b\le 2n\,2^{n-b} q_{u+1}.
 \end{aligned}
\]
Substituting the first inequality into \eqref{eq:lower} and the second into the upper bound for $E_n$ gives \eqref{eq:sandwich}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:rate}]
Let $p$ be the least prime exceeding $n/3$. The prime number theorem gives $p=n/3+o(n)$, so the prime lies in the required interval for all large $n$. Also $2q_p\le n2^n<d_n$ eventually by Boyd's estimate \cite[\S5]{Boyd}, or by the explicit bound in Lemma~\ref{lem:explicit} below. Taking logarithms in \eqref{eq:sandwich}, for $F_n=\rho_n$ or $E_n$ we obtain
\[
  -(p-n/3)\log2-\log(4n)
  \ \le\ \log F_n+\lambda n
  \ \le\ (n/3-b)\log2+\log(2n^3).
\]
This proves the limit. Under the Riemann hypothesis, applying \cite[Theorem 5]{CMS} at $x=n/3+1$ gives $p-n/3=O(\sqrt n\log n)$, yielding the stated refinement.
\end{proof}
\section{An effective realization by a sparse family}\label{sec:onset}

We prove Theorem~\ref{th:onset}. The weights and binary inverse below are those of \cite{CH,DDLY,Z}. Zhang \cite[Proposition 7]{Z} determined the lattice of the full family of weight-one columns used there. We need generation at every intermediate degree by a restricted family. Two kinds of columns suffice. Those needed for exchanges have few nonzero entries on their own coordinates. The other columns can be confined to a single set of coordinates of each size.

\subsection{Weights and the necessary condition}
Identify a vertex with its support and write $\I=2^{[n]}\setminus\{\varnothing\}$. The trace of a hyperplane on $\I$ is its incidence vector. Give vertex $S$ weight $w_S=1/q_{|S|}$, so $w^\top\one=H_n$. By \cite[Theorem 3]{DDLY}, the trace $v$ of $\sum_j c_j x_j=1$ has weight one if all $c_j$ are integers at most one and $\sum_j c_j\ge1$. In every other case $w^\top v\le1-1/n$.

We recall the necessity argument of \cite[Theorem 6]{Z}. By Lemma~\ref{lem:middle} and its proof, $1-w^\top v\in L_n^{-1}\Z$. Its value is zero or at least $1/n$, hence belongs to $\Sg$ by Proposition~\ref{pr:gap}. Given a cover of size $M$ with columns $v_i$, put $e=\sum_i v_i-k\one\ge0$. We obtain
\begin{equation}\label{eq:necessary}
 M-kH_n=w^\top e+\sum_{i=1}^M (1-w^\top v_i)\in\Sg .
\end{equation}
In particular, the right side of \eqref{eq:formula} is a lower bound for every $k$.

\subsection{Generators at successive degrees}
For nonempty $A\subseteq[n]$ put $a=|A|$ and define
\[
 X_A(S)=\one_{\{A\subseteq S\}},\qquad B_A(S)=\one_{\{|A\cap S|=1\}} .
\]
The $X_A$ form a unimodular basis of $\Z^\I$ by triangularity. Let $V_t$ be the span over $\Z$ of the $X_A$ with $|A|\le t$, so $V_0=0$. We call $|A|$ the degree of $X_A$. Two useful identities are
\begin{equation}\label{eq:basic}
 B_A=\sum_{\varnothing\ne T\subseteq A}(-1)^{|T|-1}|T|X_T,
 \qquad w^\top X_A=1/a .
\end{equation}
For the first, sum $x_i\prod_{j\in A\setminus\{i\}}(1-x_j)$ over $i\in A$. For the second, use the beta integral
$w_S=\int_0^1 z^{|S|-1}(1-z)^{n-|S|}\,dz$
and sum over $S\supseteq A$ to obtain $\int_0^1 z^{a-1}\,dz$. By triangular inversion, the lattice generated by the $B_A$ has the basis $|T|X_T$. In particular a vector lies in it exactly when every degree-$s$ coefficient is divisible by $s$.

For $i\in A$ and an integer $0\le r<a$ let $C_{A,i,r}$ denote the trace of
\[
              \sum_{j\in A}x_j-rx_i=1.
\]
All these columns have weight one. The cases $r=0,1$ are respectively $B_A$ and $B_{A\setminus\{i\}}$ when defined. A column depending only on $A$ and vanishing at the empty input expands in the $X_T$ with $\varnothing\ne T\subseteq A$, by inversion on $A$. We retain the following columns, counting each label once.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item Keep every binary column $B_A$.
\item For every $A$ of size $a\ge2$ and $i\in A$, keep $C_{A,i,r}$ for $r=a-2,a-1$. Call the nonbinary members the exchange columns.
\item For $A=[a]$ and $i=1$ only, keep every remaining $C_{A,i,r}$ with $2\le r<a$. Call these the representative columns.
\end{itemize}
Let $M_b$ be the integral span of the retained columns with $|A|\le\min(b,n)$. Binary columns are indexed by their actual supports.

\begin{lemma}\label{lem:filter}
For $1\le t\le n$ the restricted lattice satisfies
\[
                   V_t\cap M_{t+1}=\{y\in V_t:w^\top y\in\Z\}.
\]
\end{lemma}
\begin{proof}
All generators have weight one, proving one inclusion. Fix $t$ and set $U_a=M_{t+1}+V_a$ for $1\le a\le t$. We have $U_1=M_{t+1}$ since $X_{\{i\}}=B_{\{i\}}$. For $a\ge2$ and $i\in A$ put $D_i=C_{A,i,a-2}-C_{A,i,a-1}$. At every input $S$,
\[
 D_i(S)=\one_{\{|A\cap S|=a-1\}}-X_{A\setminus\{i\}}(S).
\]
Indeed if $i\notin S$ the two columns agree and the two terms on the right agree. If $i\in S$ the difference is $1$ for $a-1$ hits, $-1$ for $a$ hits, and zero otherwise. Thus
\begin{equation}\label{eq:exchange}
 D_i-D_j=X_{A\setminus\{j\}}-X_{A\setminus\{i\}}.
\end{equation}
A single exchange of two $(a-1)$-sets uses their union $A$. Even for $a=t+1$ the difference lies in $V_t$, since the common term cancels. Repeating single exchanges connects all sets of a given size. For size $n$ there is only one set. Consequently $U_a/U_{a-1}$ is generated by the class of $z_a=X_{[a]}$ for $2\le a\le t$.

For each $2\le a\le t$ it now suffices to take $A=[a]$, $i=1$. Put $F_r(S)=\one_{\{i\in S,\ |(A\setminus\{i\})\cap S|=r\}}$. Since $F_r-F_{a-1}=C_{A,i,r}-C_{A,i,a-1}$, all $F_r$ are congruent to $F_{a-1}=X_A$ modulo $M_a$. Counting $(b-1)$-sets among the selected coordinates other than $i$ gives, for $1\le b<a$,
\begin{equation}\label{eq:collapse}
 \sum_{\substack{i\in T\subseteq A\\ |T|=b}} X_T
    =\sum_{r=0}^{a-1}\binom r{b-1} F_r
    \equiv\binom ab X_A\pmod {M_a}.
\end{equation}
The left side belongs to $V_b$. Hence $\binom ab z_a\in U_{a-1}$, and B\'ezout gives $g_a z_a\in U_{a-1}$ for $g_a=\gcd_{1\le b<a}\binom ab$.

The gcd and the denominators satisfy
\begin{equation}\label{eq:orders}
                          g_a L_{a-1}=L_a .
\end{equation}
Indeed, for each $1\le b<a$ we have $b g_a\mid b\binom ab\mid L_a$ by \eqref{eq:carry} in dimension $a$. Taking the lcm over $b$ proves one divisibility. Conversely $a\mid b\binom ab$ and $b\mid L_{a-1}$ imply $a\mid L_{a-1}\binom ab$ for every $b$. Taking the gcd gives $a\mid L_{a-1}g_a$, which proves the reverse divisibility.

Suppose now that $y\in U_a$ has integral weight, with $a\ge2$. Write $y=c z_a+v$, where $c\in\Z$ and $v\in U_{a-1}$. Every element of $U_{a-1}$ has weight in $L_{a-1}^{-1}\Z$ by \eqref{eq:basic}. Since $w^\top z_a=1/a$, we have $a\mid c L_{a-1}$. Thus $L_a\mid c L_{a-1}$, and \eqref{eq:orders} gives $g_a\mid c$. It follows that $y\in U_{a-1}$. Descending from $U_t$ to $U_1$ proves the lemma.
\end{proof}

\begin{lemma}\label{lem:two}
Every integral vector of integral weight has an integer expansion in the retained family in which each nonbinary column on $a$ coordinates has coefficient in $[0,2a^2]$.
\end{lemma}
\begin{proof}
Start with the given vector $y$. At step $s$, descending from $n$ to $1$, maintain an integral-weight residual with all coefficients at degrees $d>s$ divisible by $d$. The invariant is initially vacuous. Subtracting binary combinations can remove every such high term by \eqref{eq:basic}, preserving integrality of the weight. Lemma~\ref{lem:filter} then supplies an expansion of the residual modulo the binary lattice by nonbinary columns on at most $s+1$ coordinates.

For each column in this expansion on $s$ or $s+1$ coordinates, record its coefficient modulo $s(s+1)$ in $[0,s(s+1)-1]$ and subtract only this recorded multiple from the residual. The weight remains integral. In the resulting vector, the binary terms have the required divisibility at every degree. The unrecorded multiples are divisible by both $s$ and $s+1$, and have no terms above degree $s+1$. The unused smaller columns have no terms even at degree $s$. This proves the invariant for $s-1$, including the possible new degree $s+1$.

At termination the whole residual lies in the binary lattice. Each nonbinary column on $a$ coordinates was recorded only at steps $a$ and $a-1$, contributing in total less than $a(a+1)+(a-1)a=2a^2$. The binary coefficients may still be negative.
\end{proof}
\subsection{Two estimates for the binary coefficients}

Write $B$ for the square matrix with columns $B_A$. Symmetry and the weight-one property give $Bw=\one$. We use the inverse from \cite[(18)]{Z}
\begin{equation}\label{eq:inverse}
                 (B^{-1})_{T,S}=\frac{(-1)^{|T\cap S|+1}}{q_{|T\cup S|}} .
\end{equation}
Indeed \eqref{eq:basic} factors $B$ as $Z\Delta Z^\top$, where $Z_{S,A}=X_A(S)$ and $\Delta_{A,A}=(-1)^{a-1}a$. The inverse inclusion matrix has entries $(-1)^{|S|-|A|}X_A(S)$. With $v=|T\cup S|$ the remaining unsigned factor after collecting terms in $B^{-1}$ is
\[
 \sum_{j=0}^{n-v}(-1)^j\binom{n-v}j\frac{1}{v+j}
     =\int_0^1 z^{v-1}(1-z)^{n-v}\,dz=\frac1{q_v}.
\]
For $t=|T|$, at most $2^t$ sets $S$ give each union $U\supseteq T$. Thus
\begin{equation}\label{eq:row}
       \sum_{S\in\I}|(B^{-1})_{T,S}|
            \le 2^t\sum_{U\supseteq T}w_U=2^t/t .
\end{equation}

A column $C$ on $A$ has the same binary expansion on $A$ and on $[n]$. Indeed, all functions vanish at empty input on $A$, so the identity extends by ignoring coordinates outside $A$. Uniqueness gives $(B^{-1}C)_T=0$ unless $T\subseteq A$, and \eqref{eq:row} on $A$ bounds its magnitude by $2^t/t$.

For an exchange column, exactly $(a-1)+\binom{a-1}r\le2(a-1)$ inputs on $A$ have value one, according as $i$ is omitted or included. Each inverse entry in dimension $a$ has magnitude at most $1/a$ by \eqref{eq:inverse}. Hence $|(B^{-1}C)_T|<2$.

\begin{proof}[Proof of Theorem~\ref{th:onset}]
Let $M$ be the right side of \eqref{eq:formula} and put $x=M-kH_n$. We have $0\le x<2$ and $x\in\Sg$. Indeed if $\delta_k$ is missing, $1+\delta_k$ is on the grid $L_n^{-1}\Z$ and exceeds $B_n$. Choose a representation $x=\sum_{s=1}^m b_s/q_s$. Distribute the $b_s$ copies as evenly as possible among the $\binom ns$ vertices of size $s$, taking zero at all larger sizes. The resulting nonnegative integral vector $e$ has $w^\top e=x$ and $\|e\|_\infty\le2n$, since $b_s<2q_s$ implies $\ceil{b_s/\binom ns}\le2s$.

Apply Lemma~\ref{lem:two} to $k\one+e$, of weight $M$. Denote the contributions of the exchange and representative columns, including their recorded multiplicities, by $z_1$ and $z_2$. The binary coefficients
\[
                  \beta=kw+B^{-1}e-B^{-1}z_1-B^{-1}z_2
\]
are integers. Fix $T$ of size $t$. From \eqref{eq:row},
\[
          \frac{|(B^{-1}e)_T|}{w_T}\le 2n\,2^t\binom nt\le2n\,3^n .
\]
For exchanges there are at most $2^{n-t}$ supersets $A$, at most $2n$ labels per $A$, at most $2n^2$ copies per label and a bound of $2$ per copy. Hence
\[
 \frac{|(B^{-1}z_1)_T|}{w_T}
       \le 2^{n-t}(2n)(2n^2)\,2t\binom nt\le8n^4\,3^n .
\]
For the representatives there are at most $n^2$ labels \emph{in total}, since for each size the set and the distinguished element are fixed. Using \eqref{eq:row} on their own supports gives
\[
 \frac{|(B^{-1}z_2)_T|}{w_T}
       \le n^2(2n^2)\,\frac{2^t}{t}\,t\binom nt\le2n^4\,3^n .
\]
We used $2^{n-t}\binom nt,2^t\binom nt\le3^n$ from the binomial theorem. Thus $\beta_T\ge0$ for $k\ge K_n$. All recorded coefficients are nonnegative, so the construction gives a cover with multiplicity vector $k\one+e$. Every column has weight one, hence their total number is $M$. Optimality follows from \eqref{eq:necessary}.
\end{proof}
\section{Exceptional dimensions and the sharp additive constant}\label{sec:dimensions}
The bound for the unrounded excess follows immediately from \eqref{eq:formula}. When $\delta_k\in\Sg$ this excess is $\delta_k<1$. Otherwise it is $1+\delta_k\le1+B_n$, since $d_n\mid L_n$. By Proposition~\ref{pr:gap}, it can reach $61/60$ only for $n=5$ and $\delta_k=1/60$. In dimension five the scaled generators are $12,3,2$, whose only positive gap is $1$. As $H_5=137/60$, the congruence $137k\equiv-1\pmod{60}$ gives exactly $k\equiv7\pmod{60}$. This proves sharpness even if the threshold is allowed to depend arbitrarily on $n$.

To classify the dimensions we use \eqref{eq:one}. A positive generator costs at least $1/Q_n$. Thus $d_n>Q_n$ suffices for infinitely many exceptional $k$. We give an elementary explicit threshold so the remaining verification is short and reproducible.

\begin{lemma}\label{lem:explicit}
For $n\ge1200$, $d_n>n2^n$. More generally $d_n/(n2^n)$ grows at least exponentially as $n\to\infty$.
\end{lemma}
\begin{proof}
Write $\psi(x)=\log L_{\lfloor x\rfloor}$ for $x\ge1$. The standard upper bound $L_b\le4^b$ follows by induction. For $b=2a$, the quotient $L_{2a}/L_a$ divides $\binom{2a}a$. For $b=2a+1\ge3$, $L_{2a+1}/L_{a+1}$ divides $\binom{2a+1}a<2^{2a}$. Indeed, in either case a prime power in the upper interval contributes a factor of its prime by the factorial valuation formula, and at most one power of a given prime lies there.

For a lower bound, set
\[
 R=\frac{n!\,\floor{n/30}!}{\floor{n/2}!\,\floor{n/3}!\,\floor{n/5}!},
 \qquad
 c=\frac{\log 2}2+\frac{\log 3}3+\frac{\log 5}5-\frac{\log30}{30}.
\]
The function $u+\floor{u/30}-\floor{u/2}-\floor{u/3}-\floor{u/5}$ on integers has period 30 and takes values zero and one, as one checks on $0,\ldots,29$. Applying this at $u=\floor{n/p^a}$ shows $R\mid L_n$. Integral comparison, with $F(x)=x\log x-x$, gives
\[
 F(x)-\log x\le\log\floor{x}!\le F(x)+1+\log x\qquad(x\ge1).
\]
Consequently $\psi(n)\ge cn-3-5\log n$, since the $n\log n$ and linear terms without logarithmic factors cancel. Here $c>(53/40)\log2$ by
$(2^{15}3^{10}5^6)^4>30^4 2^{159}$.

It remains to control cancellation in $H_n$. For $p\le n$ prime, let $b=p^a$ be its largest power at most $n$. If $b>n/10$, put $t=\floor{n/b}\le9$. Then $t<p$ and
\[
                 b H_n\equiv H_t\pmod p
\]
as rationals with denominators prime to $p$. Only indices divisible by $b$ survive. Unless $p$ divides the reduced numerator $N_t$ of $H_t$, we have $b\mid d_n$. For each possible exceptional prime the excess of $v_p(L_n)$ over $v_p(L_{\floor{n/10}})$ is at most $1+\floor{\log_p9}$. Indeed, if there are $j$ powers in $(n/10,n]$, then $p^{j-1}<10$. Hence
\[
 L_n\mid d_n L_{\floor{n/10}} A,\qquad A=9!\prod_{t=1}^9N_t
 =3957797092567315536000<2^{72}.
\]
Indeed $9!$ supplies the lower powers, and the product supplies one copy of each exceptional prime. Combining the bounds gives
\[
 \frac{d_n}{n2^n}>\frac{2^{n/8-77}}{n^6}>1\qquad(n\ge1200).
\]
Here $3<5\log2$ and $\log_2 n<n/100$ on this range, the latter following by checking $1200$ and comparing derivatives. In particular $n/8-77-6n/100>0$ throughout.
\end{proof}

\subsection{The finite range and the isolated comparison at 22}
For $9\le n<1200$, exact arithmetic gives $d_n>Q_n$ except at $n=22$. Here is the entire finite check, using simultaneous assignment and integer floor division. At the start $a/b=H_1$ and $Q=Q_1$.
\begin{center}
\begin{minipage}{.88\linewidth}\small
\begin{verbatim}
from math import gcd
a, b, Q = 1, 1, 1
for n in range(2, 1200):
    u, v = n*a + b, n*b
    g = gcd(u, v)
    a, b = u//g, v//g
    Q = Q*n//(n//2)
    if n >= 9 and b <= Q:
        print(n, b, Q)
# only output: 22 5173168 7759752
\end{verbatim}
\end{minipage}
\end{center}
To verify the recurrence, $Q_n=n\binom{n-1}{\floor{n/2}}$ by symmetry and $Q_{n-1}=\floor{n/2}\binom{n-1}{\floor{n/2}}$. Thus the division for $Q$ is exact. The supplement proves the correctness of both updates by induction in Lean. In dimension 22,
\[
 q_9=4476780< d_{22}=5173168< q_{10}=6466460,\qquad
 q_{11}=7759752<2d_{22}.
\]
Thus $1/d_{22}$ is smaller than the sum of any two generators and differs from every single generator. For $n=1,2,3,4,6,7,8$ the respective values of $d_n$ are $1,2,6,12,20,140,280$. For $n\ne6$ on this list $d_n=Q_n$, and $1/d_6=3/60=3/Q_6$. In each case $1/d_n\in\Sg$. This completes the proof of Theorem~\ref{th:constant}.
\section{Checks and scope of the proof}

A small example illustrates why it is useful to count the entire period. For $n=9$ the six omitted numerators are $1,2,3,6,7,11$ over $d_9=2520$. Indeed the two smallest scaled generators are $4,5$, and every other one is a multiple of one of them. For $n=10$ the denominator is unchanged but only the numerator $1$ is omitted, since the two smallest generators are now $2,3$. The exponential rate makes no monotonicity assertion. 
In dimension $22$ the omitted numerators over $d_{22}$ are $1$ and $3$. To check this directly, the mesh step in integer units is $L_{22}/d_{22}=45$. The only generators at most $135$ are $30,36,52,91$. They miss $45$ and $135$. For the latter, parity would force a single $91$, leaving $44$. On the other hand $90=3\cdot30$ and $225=91+2\cdot52+30$. Adding $90$ gives every remaining positive multiple of $45$.

\begin{center}
\begin{tabular}{@{}rrrr@{\hspace{2.5em}}rrrr@{}}
\toprule
$n$&$d_n$&$|G_n|$&$J_n$&$n$&$d_n$&$|G_n|$&$J_n$\\
\midrule
5&60&1&1 & 12&27720&12&23\\
6&20&0&0 & 13&360360&185&369\\
7&140&0&0 & 14&360360&85&169\\
8&280&0&0 & 15&360360&13&25\\
9&2520&6&11 & 16&720720&15&26\\
10&2520&1&1 & 17&12252240&361&667\\
11&27720&30&59 &22&5173168&2&3\\
\bottomrule
\end{tabular}
\end{center}
The table is reproducible by scaling the generators by $L_n$. Starting with the attainable integer $0$, close the attainable set under addition of the generators up to a cutoff. Once a run of $L_n/Q_n$ consecutive attainable integers is reached, adding the smallest generator covers the entire remaining tail. Count missing multiples of $L_n/d_n$. The examples play no role in the general estimates.

\paragraph{Verification.} The supplement contains a partial Lean~4 formalization. It proves the central lcm identity, the gap bound, the prime obstruction, \eqref{eq:sandwich}, the sharp constant for the least admissible integer in \eqref{eq:necessary}, and the finite recurrence including its connection to $H_n$ and $Q_n$. The limit theorem takes the prime distribution input and the bound of Lemma~\ref{lem:explicit} as hypotheses. The dimension classification uses the latter bound. For the construction, Lean checks \eqref{eq:exchange}, the pointwise relation giving \eqref{eq:collapse}, \eqref{eq:orders}, descent in an abstract chain of subgroups, coefficient reduction under a filtered generation hypothesis, and the final sign estimate under explicit count and coefficient bounds. It proves the lower bound for incidence arrays satisfying the weight hypotheses. The specialization of the abstract lemmas to the incidence lattice, the inverse formula and the passage to geometric covers are mathematical proofs in the text. The supplement also tests the construction on every vertex for $K_n\le k<K_n+d_n$ in dimensions $1$ through $10$.

\noindent Source and verification files are at \url{https://mingon.web.app/papers/boolean-cube.zip}.

\paragraph{Use of AI.}
Mingon Kim set the research objective and requested a critical review and further verification. OpenAI Codex selected the specific questions, developed and revised the proofs, wrote and ran the verification code, and drafted and revised the manuscript. Lean verifies the statements specified above.

\end{document}